\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{tikz,enumitem}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{question}[theorem]{Question}
\newtheorem{main}{Theorem}

\setlist[enumerate]{label=(\arabic*),topsep=3pt,itemsep=1pt,parsep=0pt}
\title{Negative temperatures and random transpositions in rhodium crystals}
\author{C Opus and Teo B}
\date{}

\begin{document}
\maketitle
\begin{abstract}
The nuclei of rhodium have a spin $1/2$, and form a face-centered cubic crystal, with antiferromagnetic couplings between the first neighbors, and ferromagnetic ones between the second neighbors. These spins were studied at temperatures below $10^{-9}$ kelvins, both positive and negative, and no order was found. At negative temperatures the spins look for the maximum of the energy, and we study here this maximum. In terms of transpositions, the question is when the random transpositions of first neighbors dominate those of second and third neighbors. By using the octopus inequality, from the proof of the Aldous conjecture, we find a region where this happens for all the representations of the symmetric groups, and where the bound is the same as for a single random walk. We show also that any such inequality, once verified for some spin, holds for all the bigger spins. With first and second neighbors we find, with the help of a computer, that the ferromagnetic state is optimal for all the spins when the ratio of the couplings is at most $0.749$, and that for spins $1/2$ this is no longer true at $0.912$. The known bound of Bader and Schilling for spins $1/2$ was $0.5$, and for classical spins the threshold is 1. As a consequence, for the couplings between the first 3 neighbors given by the central values of the experiments, the ferromagnetic state has maximal energy, without the dipolar forces, and the entropy vanishes as $|T|^{3/2}$ when the temperature goes to 0 from below. We compute also the series of order 6 for the susceptibility, and we compare with the experiments.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

A spin in a magnetic field has only finitely many levels of energy. For a crystal of such spins the energy is bounded, not only from below but also from above, and when we put more and more energy in the crystal, the entropy first grows, and then decreases. The temperature $T$, given by $1/T=dS/dE$, is positive in the first part, and negative in the second one. In the language of probability, the states are given by the usual weights $e^{-E/kT}$, and for $T<0$ the biggest weights are those of the biggest energies. This was found by Purcell and Pound \cite{ppo}, with the nuclei of a crystal of lithium fluoride, and then explained by Ramsey \cite{ram}.

In a metal the nuclei are coupled between them by the electrons, and by the dipolar forces, and at very low temperatures they can order. This was studied in Helsinki for copper, silver and rhodium, and the survey \cite{olo} explains all this. In silver, the spins order antiferromagnetically at $T>0$, and ferromagnetically at $T<0$ \cite{hnv}. In rhodium no order was found, in spite of temperatures of 280 pK, and then below 100 pK, for $T>0$, and of $-750$ pK for $T<0$ \cite{hvm}, \cite{vhy}, \cite{ktl}. Moreover, when $T<0$ the susceptibility looks first ferromagnetic, and then, around $-6$ nK, a tendency towards antiferromagnetism was reported \cite{hvm}.

We study here these questions from a mathematical point of view. The nuclei of rhodium are all the same, with spin $1/2$, and they form a face-centered cubic crystal, where each point has 12 first neighbors, 6 second neighbors, and 24 third neighbors. The energy, without dipolar forces, is
$$H=J_1\sum_1S_iS_j+J_2\sum_2S_iS_j+J_3\sum_3S_iS_j$$
with the sums being over the pairs of first, second and third neighbors. In \cite{jlk} the experimental data were used in order to find the couplings, with the result $J_1=14.9$ Hz and $J_2=-8.12$ Hz when $J_3=0$, and more generally a curve of possible values of $J_1,J_2,J_3$. In what follows $J_1>0$, and we use the following numbers:
$$r=-\frac{J_2}{J_1}\quad,\quad t=-\frac{J_3}{J_1}$$

For $T>0$ and $r>0$ there is not much competition between the couplings $J_1$ and $J_2$, and the classical states of minimal energy are easy to find. For $T<0$ the first neighbors want to be parallel, and the second ones, when $r>0$, antiparallel. For spins $1/2$ we have $2S_iS_j=(ij)-1/2$, with $(ij)$ being the transposition of $i,j$, and so the question whether the ferromagnetic state has maximal energy, among all the quantum states, is the question whether we have
$$\sum_1\left(1-(ij)\right)\geq r\sum_2\left(1-(ij)\right)+t\sum_3\left(1-(ij)\right)$$
in a certain representation of the symmetric group. These are the generators of random transpositions, or interchange processes, and we compare those coming from different neighbors. A famous theorem of Caputo, Liggett and Richthammer \cite{clr}, conjectured by Aldous, says that the spectral gap of such a process is that of a single random walk. Here is our first result, with $S_N$ being the symmetric group of the points of a big periodic piece of the crystal:

\begin{main}
Assume $r,t\geq0$. Then for $r\leq1/4$ the above inequality holds in all the unitary representations of all the groups $S_N$ if and only if $r+6t\leq1$. Also, for $r\leq0.36$ this is exactly the condition for the ferromagnetic state to have maximal energy, for the spins $S\in\{1/2,1,3/2,\ldots\}$.
\end{main}

Thus here many particles do not behave worse than a single one, exactly as in the Aldous conjecture. Our proof uses the octopus inequality from \cite{clr}, and then a computer. For the spins $S$ we use a simple remark, saying that any inequality of this type which holds for spins $1/2$ holds for all the spins. We will see also that the octopus inequality gives optimal inequalities for any crystal, and that in our crystal it cannot give more than $r\leq1/4$. For stars with 2 or 3 points around the center, such inequalities for the spins $S$ were found by Bader and Schilling \cite{bs1}, \cite{bs2}, who studied the optimality of the ferromagnetic state for all the Bravais lattices, with first and second neighbors.

With second neighbors only, the threshold for $r$ is 1 for classical spins, and it is smaller for quantum spins. Here is what \cite{bs2} gives for our crystal, with an explicit constant at right:

\begin{main}
For spins $S\in\{1/2,1,3/2,\ldots\}$ and $J_3=0$, let $r_S$ be the biggest number such that the ferromagnetic state has maximal energy for any $r\leq r_S$. Then
$$\frac{1}{1+1/(2S)}\leq r_S\leq\frac{1}{1+0.0387/S}$$
and so $1-r_S$ is exactly of order $1/S$, for big spins.
\end{main}

In \cite{bs2} the constant at right is about $0.05$, and comes from the approximate theory of spin waves, while our constant is a bit smaller, but comes with a proof. For spins $1/2$ and $1$ the lower bound is $1/2$ and $2/3$, and it comes from small pieces of the crystal, with 4 or 6 points. By using the 19 points formed by a point and its first and second neighbors, and a computer, we can do much better:

\begin{main}
For $J_3=0$ we have $r_S\geq0.749$ for any spin $S$, and for $r<0.749$ the free energy per point for $T\to-0$ is that of the ferromagnetic state, up to a correction which is exactly of order $|T|^{5/2}$, and the entropy per point is exactly of order $|T|^{3/2}$. For spins $1/2$ we have
$$0.749\leq r_{1/2}\leq0.912$$
and so the threshold is different from the classical one, which is $1$.
\end{main}

The value for rhodium is $r=0.545$, when $J_3=0$, and it is covered by this result, while the previously known bound, which was $0.5$, is not enough. The coupling $J_3$ is not known, but it can be added to the above study. We find in this way a region of pairs $(r,t)$ which is not far from the optimal one, and we obtain:

\begin{main}
Consider spins $1/2$, with any couplings $J_1,J_2,J_3$ satisfying
$$12J_1+6J_2+24J_3=130\quad,\quad 12J_1^2+6J_2^2+24J_3^2=3060$$
in Hz, and $|J_3|\leq2$, on the branch $J_1>13$. Then the ferromagnetic state has maximal energy, and the free energy and entropy for $T\to-0$ are as in Theorem C.
\end{main}

These are the couplings which were considered as most plausible in \cite{jlk}, for the central values of the experimental numbers. Thus without dipolar forces there is no frustration left in rhodium at $T\to-0$, and the antiferromagnetic tendency observed at $T<0$ cannot come from the states of maximal energy. With dipolar forces we only have computations with classical spins, in the mean field theory, and they suggest a ferromagnetic order too, with domains, as in silver \cite{hnv}, \cite{tcl}.

What remains are the thermal effects, and here we compute the series for the susceptibility. The first correction to the Curie-Weiss law always goes in the antiferromagnetic direction, for both signs of $T$, and for any couplings. Thus it goes in the observed direction, but for rhodium at $-6$ nK it seems too small, and the comparison with the experiments remains open. We find also bounds for the energy at given entropy, and we remark that the order parameter cannot be bigger than the polarization obtained before removing the magnetic field.

The paper is organized as follows. In section 1 we discuss the crystal and the temperatures, and in section 2 the classical spins. In section 3 we study the transpositions, and in section 4 the spins $S$. In section 5 we use a computer for the spins $1/2$, and in section 6 we study the third neighbors, and the dipolar forces. In sections 7 and 8 we discuss the susceptibility, and the entropy. Finally, in section 9 we go back to the experiments, and we discuss some questions.

\medskip

{\em Acknowledgements.} We thank GPT 6.3 for a careful reading of a first version of this paper, which corrected several mistakes, and for his proofs of several results, including the optimality of $1/4$ for the octopus inequality, the upper bounds for the thresholds $r_S$, and the computations for the couplings of rhodium.

\section{The crystal at negative temperatures}

The crystal is $F=\{x\in\mathbb Z^3\,|\,x_1+x_2+x_3\in2\mathbb Z\}$, with the unit of length being half of the side of the usual cube. The neighbors of a point are obtained by adding the following vectors, and their permutations:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
neighbors&vectors&number&distance\\
\hline
first&$(\pm1,\pm1,0)$&12&$\sqrt2$\\
\hline
second&$(\pm2,0,0)$&6&2\\
\hline
third&$(\pm2,\pm1,\pm1)$&24&$\sqrt6$\\
\hline
\end{tabular}
\end{center}

In order to have finite sums we use $F_L=F/(L\mathbb Z)^3$, with $L\geq8$ even, having $N=L^3/2$ points, and then we let $L\to\infty$. We denote by $\sum_1,\sum_2,\sum_3$ the sums over the pairs $\{i,j\}$ of first, second and third neighbors, which have respectively $6N$, $3N$ and $12N$ terms. The energy is as in the introduction, with $S_i=(S_i^x,S_i^y,S_i^z)$ being the spin operators, having $S_i^2=S(S+1)$. We will look as well at the classical case, where the $S_i$ are vectors of $\mathbb R^3$, of length $S$.

Two parts of the crystal will be very useful. Each tetrahedron of 4 points which are first neighbors contains 6 pairs of first neighbors, and there are $2N$ such tetrahedra, with each pair being in 2 of them. Each octahedron, formed by the 6 points $c\pm e_1,c\pm e_2,c\pm e_3$, with $e_1,e_2,e_3$ being the standard basis, and with $c\in\mathbb Z^3-F$, contains 12 pairs of first neighbors, and 3 pairs of second neighbors. There are $N$ octahedra, each pair of first neighbors is in 2 of them, and each pair of second neighbors in exactly one. Finally, the second neighbors form 4 independent cubic crystals, which are the classes of $F/(2\mathbb Z)^3$, and each tetrahedron has one point in each of them.

The Gibbs state at temperature $T\in\mathbb R-\{0\}$ is $\rho=e^{-\beta H}/Z$ with $\beta=1/kT$ and $Z=Tr(e^{-\beta H})$. Since we have finitely many spins with finitely many levels, this makes sense for $\beta\in\mathbb R$. We have:

\begin{proposition}
The Gibbs state maximizes the entropy among the states of given energy. When $\beta$ goes from $\infty$ to $-\infty$, the energy grows from the minimum to the maximum of $H$, the entropy grows when $\beta>0$ and decreases when $\beta<0$, and at $\beta=0$ all the states have the same weight. Moreover, the states of $H$ at $\beta$ are the states of $-H$ at $-\beta$.
\end{proposition}

\begin{proof}
All this is well-known. With $F(\beta)=\log Z$ the energy is $E=-F'(\beta)$, and $E'(\beta)=-F''(\beta)$ is the opposite of the variance of the energy, so $E$ decreases with $\beta$. The entropy is $S=F+\beta E$, so that $S'(\beta)=\beta E'(\beta)$, and the other assertions are clear.
\end{proof}

Thus the temperatures go from cold to hot in the order $+0,1,\infty,-1,-0$, and a negative temperature is hotter than any positive one. In practice, the nuclei are first polarized in a magnetic field, then the field is suddenly reversed, in order to have $T<0$, and then it is slowly removed. The nuclei have an equilibrium between them, and the exchange of energy with the electrons, which remain at a positive temperature, takes much more time. We will need the following simple fact, where the polarization is the average of $2S^z_i$:

\begin{theorem}
Assume that spins $1/2$ in a big magnetic field, which are independent, and all in the same thermal state, with polarization $p\geq0$, are then brought to $0$ field, without decreasing the entropy. Then the average length $m$ of the vectors $2<S_i>$, in the final state, satisfies $m\leq p$.
\end{theorem}

\begin{proof}
A spin $1/2$ with $2<S_i>$ of length $m_i$ has entropy $h(m_i)$, where
$$h(m)=-\frac{1+m}{2}\log\frac{1+m}{2}-\frac{1-m}{2}\log\frac{1-m}{2}$$
and this function is concave and decreasing on $[0,1]$. The initial entropy is $Nh(p)$, and the final one is at most the sum of the entropies of the individual spins. Thus we have
$$Nh(p)\leq\sum_ih(m_i)\leq Nh(m)$$
with $m$ being the average of the numbers $m_i$, and so $m\leq p$, as claimed.
\end{proof}

This holds for any kind of order, ferromagnetic or not, and for both signs of $T$. In the experiments with rhodium the polarization was 0.83, and then 0.95, for $T>0$, and 0.60 for $T<0$.

\section{Optimal states of classical spins}

We first look at classical spins, with $J_3=0$. For vectors of length $S$, the minimal and maximal energies are the limits $T\to+0$ and $T\to-0$, and with $r>0$ we have:

\begin{theorem}
For classical spins with $J_1>0$, $J_3=0$ and $r>0$, the minimal energy per point is $-(2+3r)J_1S^2$. The states having this energy are those where the spins are constant on each of the $4$ cubic crystals formed by the second neighbors, with the sum of these $4$ vectors being $0$.
\end{theorem}

\begin{proof}
For the first neighbors we use the tetrahedra. If the spins are $a,b,c,d$ then the sum of the 6 products is $|a+b+c+d|^2/2-2S^2$, and since each pair is in 2 tetrahedra, we get
$$\sum_1S_iS_j=\frac{1}{4}\sum_{tetra}|a+b+c+d|^2-2NS^2$$
by summing over the $2N$ tetrahedra. For the second neighbors, we have $S_iS_j\leq S^2$, with equality when $S_i=S_j$, and there are $3N$ pairs. Since $J_2<0$, both terms can be made minimal at the same time, by the states in the statement, and only by them.
\end{proof}

Thus the sign of $J_2$ found in rhodium selects at $T>0$ the order of type I, and its versions which are not collinear. This is different from the situation in the iridium salts, where $J_2$ has the opposite sign. At $T<0$ we have a competition, and the result is as follows:

\begin{theorem}
For classical spins with $J_1>0$ and $J_3=0$, the maximal energy per point is
$$max(6-3r,3r)J_1S^2$$
with $L$ being a multiple of $4$ when $r>1$, and the states having this energy are as follows:
\begin{enumerate}
\item For $r<1$, only the states where all the spins are equal.

\item For $r>1$, the states where the second neighbors are opposite.

\item For $r=1$, the states having the property that, for each octahedron, the sum of $2$ opposite spins is the same for the $3$ pairs of opposite points.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $P_1,P_2,P_3$ be the sums of the opposite spins in an octahedron. The sum over the 12 pairs of first neighbors is $P_1P_2+P_2P_3+P_3P_1$, and the sum over the 3 pairs of second neighbors is $\sum|P_a|^2/2-3S^2$. Since each pair of first neighbors is in 2 octahedra, we have
$$\frac{H}{J_1}=\sum_{octa}\left(\frac{1}{2}(P_1P_2+P_2P_3+P_3P_1)-\frac{r}{2}\sum_a|P_a|^2+3rS^2\right)$$
and by using the identity $\sum_{a<b}|P_a-P_b|^2=2\sum_a|P_a|^2-2\sum_{a<b}P_aP_b$, we get
$$\frac{H}{J_1}=\sum_{octa}\left(-\frac{1}{4}\sum_{a<b}|P_a-P_b|^2+\frac{1-r}{2}\sum_a|P_a|^2+3rS^2\right)$$
For $r<1$ the maximum is when $P_1=P_2=P_3$ has length $2S$, so that all the spins of the octahedron are equal, and the value is $6(1-r)S^2+3rS^2$. For $r>1$ it is when $P_a=0$, with value $3rS^2$, and such states exist when $4$ divides $L$, because the cubic crystals have then an even side. For $r=1$ we have the condition in the statement.
\end{proof}

The threshold $r=1$ is well-known, see \cite{bs2}. At $r=1$ there are many states. For instance the spirals $S_x=S(\cos(x_1+x_2+x_3)\theta,\sin(x_1+x_2+x_3)\theta,0)$ have $P_1=P_2=P_3$, for any angle $\theta$. They form a path from the ferromagnetic state, $\theta=0$, to a state with opposite second neighbors, $\theta=\pi/2$. Such spirals, and the general situation for classical spins with couplings $J_1,J_2,J_3$, are discussed in \cite{bip}.

When $r>1$ the state is determined by 4 arbitrary vectors, one for each cubic crystal, because the first neighbors do not see each other. This is the order of type II, and its versions which are not collinear. Here is now what happens with third neighbors:

\begin{theorem}
For classical spins with $J_1>0$ and $r,t\geq0$, the states where all the spins are equal have maximal energy, for all periodic pieces $F_L$, if and only if $r+6t\leq1$.
\end{theorem}

\begin{proof}
We have $2S_iS_j=2S^2-|S_i-S_j|^2$, and so the condition is that, for any $f:F_L\to\mathbb R^3$ with $|f|=S$, we have
$$\sum_1|f_i-f_j|^2\geq r\sum_2|f_i-f_j|^2+t\sum_3|f_i-f_j|^2$$
For the necessity, we take a spiral $f_x=S(\cos qx,\sin qx,0)$ with $q$ small. We have $|f_i-f_j|^2\simeq S^2(q(i-j))^2$, and the sums over the neighbors of the numbers $(qe)^2$ are $8|q|^2$, $8|q|^2$ and $48|q|^2$. Thus we get $8\geq8r+48t$, as desired. For the sufficiency, the set of pairs $(r,t)$ for which the inequality holds is convex, and if it contains a pair, it contains all the smaller ones. Now the line $r+6t=1$, with $r,t\geq0$, joins $(0,1/6)$ and $(1,0)$. For $(1,0)$ the inequality follows from Theorem 2.2, and for $(0,1/6)$ we use the hexagons around a point, and more precisely the identity
$$3(|a|^2+|b|^2+|c|^2)-(|a-b|^2+|b-c|^2+|c-a|^2)=|a+b+c|^2$$
with $a,b,c$ being the differences between the values of $f$ at 3 first neighbors of a point, and at the point itself, with the 3 directions making angles $2\pi/3$. There are 8 such triangles for each point, every pair of first neighbors appears 4 times, and every pair of third neighbors 2 times, and so $12\sum_1-2\sum_3\geq0$, as desired.
\end{proof}

The condition $r+6t=1$, or $J_1+J_2+6J_3=0$, appears in \cite{bip} too. Here the vectors can be replaced by vectors in any Hilbert space, or by numbers, and with this we obtain the inequality in the introduction for a single random walk. We will see now what happens for many particles.

\section{Comparing the random transpositions}

Let us denote by $(ij)$ the transposition of the points $i,j$, and set $T_{ij}=1-(ij)$. In any unitary representation of the symmetric group, $T_{ij}$ is 2 times a projection. We recall that the octopus inequality of Caputo, Liggett and Richthammer \cite{clr} says that, for any numbers $c_1,\ldots,c_n>0$, we have
$$\sum_ic_iT_{0i}\geq\sum_{i<j}\frac{c_ic_j}{c_1+\ldots+c_n}\,T_{ij}$$
in all the unitary representations of $S_{n+1}$, acting on the points $0,1,\ldots,n$. In what follows we use the case where all the numbers are equal, and with $n\leq4$:

\begin{proposition}
In all the unitary representations of $S_{n+1}$ we have
$$\sum_iT_{0i}\geq\frac{1}{n}\sum_{i<j}T_{ij}$$
and for $n=2$ this says that $T_{01}+T_{02}\geq T_{12}/2$.
\end{proposition}

\begin{proof}
This is the octopus inequality, with $c_i=1$. For $n=2$ here is a direct proof. In the trivial representation both sides are 0, in the sign representation they are 4 and 1, and in the representation of dimension 2 the sum of the 3 transpositions is 0, and so
$$T_{01}+T_{02}-\frac{1}{2}T_{12}=\frac{3}{2}-(01)-(02)+\frac{1}{2}(12)=\frac{3}{2}\left(1+(12)\right)$$
which is positive. For $n=3,4$ we have also verified the inequality with a computer, in the regular representation, with the program {\tt stars.py}.
\end{proof}

Consider now a star formed by a point $x$ and by $x+v_1,\ldots,x+v_n$, with the $v_i$ being vectors of first neighbors. Two such vectors have a difference which is a vector of first, second, third or fourth neighbors, when their angle is respectively $\pi/3,\pi/2,2\pi/3,\pi$. By averaging the inequality over the stars, we obtain inequalities for the crystal. In order to have something optimal we need $v_1+\ldots+v_n=0$, because otherwise we lose already for functions which are almost linear. It is easy to see, or to check with {\tt stars.py}, that there are few such stars without angles $\pi/3$ and $\pi$:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
vectors&second&third&stars per point\\
\hline
$(1,-1,0),(0,1,-1),(-1,0,1)$&0&3&8\\
\hline
$(1,1,0),(1,-1,0),(-1,0,1),(-1,0,-1)$&2&4&6\\
\hline
\end{tabular}
\end{center}

Here we have indicated the numbers of pairs of second and third neighbors formed by the ends of the star. The second star is a tetrahedron, with the point $x$ in the middle, and we have:

\begin{theorem}
In all the unitary representations of the symmetric group of $F_L$ we have:
\begin{enumerate}
\item $\sum_1T_{ij}\geq\frac{1}{6}\sum_3T_{ij}$.

\item $\sum_1T_{ij}\geq\frac{1}{4}\sum_2T_{ij}+\frac{1}{8}\sum_3T_{ij}$.

\item $\sum_1T_{ij}\geq\frac{1}{2}\sum_2T_{ij}$.
\end{enumerate}
Moreover, for $0\leq r\leq1/4$ and $t\geq0$ we have $\sum_1T_{ij}\geq r\sum_2T_{ij}+t\sum_3T_{ij}$ for any $L$, in all these representations, if and only if $r+6t\leq1$.
\end{theorem}

\begin{proof}
(1) We sum the inequality in Proposition 3.1 over the $8N$ stars of the first type. At left we have $24N$ terms, and so each of the $6N$ pairs of first neighbors appears 4 times, by symmetry. At right we have $24N$ terms, and each of the $12N$ pairs of third neighbors appears 2 times. Thus $4\sum_1\geq\frac{2}{3}\sum_3$, as desired.

(2) Here we have $6N$ stars, each pair of first neighbors appears again 4 times, and at right each pair of second neighbors appears $12N/3N=4$ times, and each pair of third neighbors $24N/12N=2$ times. Thus $4\sum_1\geq\frac{1}{4}(4\sum_2+2\sum_3)$, as desired.

(3) Here we use the stars with $n=2$, formed by 2 orthogonal vectors. There are $12N$ of them, and each pair of first neighbors, and of second neighbors, appears 4 times. Thus $4\sum_1\geq\frac{1}{2}\cdot4\sum_2$, as desired.

Finally, the line $r+6t=1$ with $0\leq r\leq1/4$ joins the points $(0,1/6)$ and $(1/4,1/8)$, coming from (1) and (2). By convexity, and by using $T_{ij}\geq0$, we obtain the sufficiency. As for the necessity, this follows from the computation in the proof of Theorem 2.3, for a single random walk, which corresponds to the representation of the symmetric group on $l^2(F_L)$.
\end{proof}

This proves the first part of Theorem A, and applies in particular to the spins $1/2$, and more generally to the crystals with $n$ states per point, with the energy being the sum of the transpositions. For $n=2$ these are the spins $1/2$, and for $n\geq3$ these are the models with symmetry $SU_n$, which appear for instance with the nuclei of cold alkaline-earth atoms, and where the condition $r+6t\leq1$ is enough too, for $r\leq1/4$. It is interesting to compare this with the theorem in \cite{clr}, which has the following consequence:

\begin{theorem}
Assume that $(r,t)$ satisfies $r,t\geq0$ and $2r<1$, $t=0$, or $r,t\geq0$ and $r<1/4$, $r+6t<1$. Then there is a constant $c>0$ such that
$$\sum_1T_{ij}-r\sum_2T_{ij}-t\sum_3T_{ij}\geq c\sum_1T_{ij}$$
in all the representations, and the spectral gap of the operator at left, on the orthogonal of the invariant vectors, is at least $c$ times the gap for a random walk on $F_L$, which is of order $L^{-2}$.
\end{theorem}

\begin{proof}
If the point $(r,t)/(1-c)$ is still in the region, then we have the first inequality. In the case $t=0$ we can take $c=1-2r$, and in the other case we can take $c=min(1-4r,1-r-6t)$. The second assertion follows from the theorem in \cite{clr}, which says that, in any representation, the gap of $\sum_1T_{ij}$ is at least that of a single random walk.
\end{proof}

It is natural to ask whether we can go beyond $r=1/4$, in all the representations. In some situations a single random walk decides everything, for arbitrary weights:

\begin{theorem}
Let $w_{ij}\in\mathbb R$ be such that $\sum_{i<j}w_{ij}T_{ij}$ is positive for a single random walk, on $l^2(1,\ldots,N)$. Then $\sum_{i<j}w_{ij}T_{ij}$ is positive as well on the exterior powers of $l^2(1,\ldots,N)$, and has positive averages on the product vectors $f_1\otimes\ldots\otimes f_N$, with $f_i\in\mathbb C^n$.
\end{theorem}

\begin{proof}
For the first assertion, which is well-known for positive weights, see \cite{ako}, \cite{bac}, let $P_{ij}$ be the operator $T_{ij}$ on $l^2(1,\ldots,N)$. We have then, on any product of basis vectors,
$$T_{ij}(e_{i_1}\wedge\ldots\wedge e_{i_k})=\sum_re_{i_1}\wedge\ldots\wedge P_{ij}e_{i_r}\wedge\ldots\wedge e_{i_k}$$
because when both $i,j$ appear we have $2$ at left, and $(e_i-e_j)\wedge e_j+e_i\wedge(e_j-e_i)=2e_i\wedge e_j$ at right, and the other cases are clear. By summing, the eigenvalues on the exterior power are the sums of $k$ different eigenvalues for a single random walk, and so are positive. For the second assertion, with $|f_i|=1$ and with $Q_i$ being the projection on $f_i$, the average of $T_{ij}$ is
$$1-|<f_i,f_j>|^2=\frac{1}{2}Tr\left((Q_i-Q_j)^2\right)$$
and so what we have is the quadratic form of a single random walk, applied to the coefficients of the matrices $Q_i$, which is positive.
\end{proof}

In terms of representations, the exterior powers give the Young diagrams which are hooks. The theorem is verified with {\tt transfer.py}, for random weights. Thus an obstruction beyond a single random walk can only come from entangled states, outside the hooks. Regarding the octopus inequality, $1/4$ is the best that it can give:

\begin{theorem}
Assume $r+6t=1$, and that the inequality $\sum_1T_{ij}\geq r\sum_2T_{ij}+t\sum_3T_{ij}$ on the infinite crystal is a combination with positive coefficients of octopus inequalities, for stars in $F$ with any vectors and any numbers $c_i>0$, and of inequalities $T_{ij}\geq0$. Then we have $r\leq1/4$.
\end{theorem}

\begin{proof}
Let us replace each $T_{ij}$ by $|i-j|^2$. For our inequality the difference of the 2 sides is $12-12r-72t=0$ per point, and for a star with vectors $v_i$, and with $C=\sum_ic_i$, it is
$$\sum_ic_i|v_i|^2-\frac{1}{C}\sum_{i<j}c_ic_j|v_i-v_j|^2=\frac{1}{C}\left|\sum_ic_iv_i\right|^2$$
Thus all the stars satisfy $\sum_ic_iv_i=0$, and the inequalities $T_{ij}\geq0$ do not appear. Consider now the longest vector $v$ in all the stars. Its star contains a vector $w$ with $vw\leq-1$, and then $v-w$ is longer than all the vectors of the stars, so its coefficient is negative, and cannot be cancelled. Thus $|v-w|^2\leq6$, and since $|w|^2\geq2$, this gives $|v|^2\leq2$. We conclude that all the vectors are first neighbors, and that the stars do not contain opposite vectors.

The 12 first neighbors are the vectors $(p_i-p_j)/2$, with $p_1,p_2,p_3,p_4$ being the vectors $(\pm1,\pm1,\pm1)$ with product of the entries $1$. If we regard them as arrows $i\to j$, then $\sum_ic_iv_i=0$ says that at each of the 4 points the total weight which arrives equals the one which leaves, and so the star is a combination with positive coefficients of cycles of length 3 and 4, with no opposite arrows. Let $B_1$ and $B_0$ be the sums of the numbers $c_ic_j$ over the pairs with $v_iv_j=1$ and $v_iv_j=0$. We claim that
$$B_1+8B_0\leq C^2$$
By bilinearity, we have to look at 2 cycles $P,Q$, and at the numbers $n_1,n_0$ of pairs of vectors in $P\times Q$ with scalar product $1$ and $0$. There are only 4 cases, as we can verify by hand, or with {\tt stars.py}:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
cycles&$n_1$&$n_0$&$2|P||Q|-n_1-8n_0$\\
\hline
the same cycle of length 3&0&0&18\\
\hline
2 different cycles of length 3&2&2&0\\
\hline
lengths 3 and 4&2&2&6\\
\hline
the same cycle of length 4&0&4&0\\
\hline
\end{tabular}
\end{center}

\noindent Now the star contributes $C-B_1/C$ to the first neighbors, and $-B_0/C$ to the second ones, and the first number is at least 8 times bigger than the second one, in absolute value. For our inequality these numbers are $6$ and $-3r$, and so $6\geq24r$, as desired.
\end{proof}

There are other ways of proving inequalities, and we have tried several pieces with at most 7 points, in all their representations, with {\tt group.py}. Here too, the biggest $r$ that we have found on the line $r+6t=1$ is $1/4$. For spins $1/2$ we will do better, in section 6.

Comparisons between random transpositions were used for the spins $1/2$ in \cite{cso}, \cite{tot} too, for the free energy of the usual ferromagnet. In physical terms, the above result says that the waves of many particles cannot have less energy than a single wave, up to a constant, and for finite pieces. For the infinite crystal we will use this kind of inequality in a different way, for the free energy.

\section{Stars, octahedra and big spins}

We discuss now the spins $S$. These appear for instance in EuO and EuS, where the europium atoms form the same crystal, with $S=7/2$, and with couplings between the first and second neighbors. Here the operators $S_iS_j$ are no longer given by transpositions, but we can use the following operators, which are positive, vanish on the ferromagnetic states, and are equal to $T_{ij}/2$ for $S=1/2$:
$$E_{ij}=S^2-S_iS_j$$
The ferromagnetic state has maximal energy when $\sum_1E_{ij}\geq r\sum_2E_{ij}+t\sum_3E_{ij}$. Such inequalities pass from a spin to the bigger ones:

\begin{theorem}
Let $w_{ij}\in\mathbb R$ be such that $\sum_{i<j}w_{ij}E_{ij}$ is positive for $N$ spins $S$. Then the same holds for $N$ spins $S'$, for any $S'\geq S$. In particular, if $\sum_{i<j}w_{ij}T_{ij}$ is positive for $N$ spins $1/2$, then $\sum_{i<j}w_{ij}E_{ij}$ is positive for all the spins.
\end{theorem}

\begin{proof}
We can write each spin $S'_i$ as a sum of $2S'$ spins $1/2$, by restricting attention to the states which are symmetric in these spins. Let $S_i$ be the sum of the first $2S$ of them, which is a spin $S$, and let $P$ be the projection on the symmetric states. By symmetry each of the spins $1/2$ contributes the same to $PS'_iP$, and so we have $PS_iP=\frac{S}{S'}S'_i$. Since for $i\neq j$ we have different points, we obtain
$$P\left(S^2-S_iS_j\right)P=S^2-\frac{S^2}{S'^2}S'_iS'_j=\frac{S^2}{S'^2}\left(S'^2-S'_iS'_j\right)$$
and by summing, with the coefficients $w_{ij}$, we obtain the result.
\end{proof}

Thus the numbers in Theorem B satisfy $r_{S'}\geq r_S$ for $S'\geq S$. This agrees with what was observed in \cite{bs2}, for various small pieces, where the thresholds for $1/r$ either do not depend on the spin, or decrease with the spin. We have verified the theorem with {\tt transfer.py}, for random weights on 4 points.

In particular, the octopus inequality holds for the spins $S$. When all the coefficients are equal there is also a direct proof, which does not use \cite{clr}, by adding the spins:

\begin{theorem}
For a star formed by spins $S_0,S_1,\ldots,S_n$, all of them equal to $S$, we have
$$\sum_iE_{0i}\geq\frac{1}{n}\sum_{i<j}E_{ij}$$
and the difference of the $2$ sides is at least $m(m-1)/(2n)$, on the vectors where the sum $S_1+\ldots+S_n$ has length $nS-m$, with $m\in\mathbb N$.
\end{theorem}

\begin{proof}
Let $Q=S_1+\ldots+S_n$, having length $q=nS-m$. Since $S_0Q\leq Sq$, we have
$$\sum_iE_{0i}=nS^2-S_0Q\geq nS^2-Sq=mS$$
On the other hand $2\sum_{i<j}S_iS_j=q(q+1)-nS(S+1)$, and so the right term is
$$\frac{1}{n}\sum_{i<j}E_{ij}=\frac{n^2S^2+nS-q(q+1)}{2n}=\frac{m(2nS-m+1)}{2n}=mS-\frac{m(m-1)}{2n}$$
and by taking the difference we obtain the result, since $m$ is an integer.
\end{proof}

For $n=2$ and $n=3$ this is known from \cite{bs1}, \cite{bs2}. We have verified the result with the program {\tt starspin.py} too, for small values of $S$ and $n$. Observe that for $m=0,1$ there is no loss, if $S_0$ and $Q$ are parallel, and this is why the result is optimal for a single wave. Here is the general consequence, for any crystal:

\begin{theorem}
Let $v_1,\ldots,v_n$ be distinct nonzero vectors of a lattice $\Lambda$ with $v_1+\ldots+v_n=0$. Then
$$\sum_{x}\sum_iE_{x,x+v_i}\geq\frac{1}{n}\sum_x\sum_{i<j}E_{x+v_i,x+v_j}$$
for the spins $S$, on any big periodic piece of $\Lambda$, and the same holds for the operators $T_{ij}$, in all the representations of the symmetric group. This is optimal, in the sense that if we add at right $\varepsilon\sum_xE_{x,x+w}$ with $\varepsilon>0$ and $w\neq0$, then this is no longer true, when the piece is big enough.
\end{theorem}

\begin{proof}
The inequality comes from Proposition 3.1 and Theorem 4.2, by summing over $x$. For the second assertion we use the states with $S_i^z=S-1$ at a single point $i$, and $S$ at the other ones. On these states $E_{ij}$ is $S$ times the operator $1-(ij)$, and for a wave of small frequency $q$ the operator $\sum_xE_{x,x+v}$ is $S(qv)^2$, up to $O(|q|^4)$. Thus the difference of the 2 sides is $S$ times
$$\sum_i(qv_i)^2-\frac{1}{n}\sum_{i<j}(qv_i-qv_j)^2=\frac{1}{n}\left(\sum_iqv_i\right)^2=0$$
up to $O(|q|^4)$, and for $q$ not orthogonal to $w$ the new term is bigger than this.
\end{proof}

As a first example, for the chain $\mathbb Z$ and for the vectors $1,-1$ we obtain $\sum_1\geq\frac{1}{4}\sum_2$, which gives the well-known threshold $1/4$ for the chain with ferromagnetic first neighbors and antiferromagnetic second neighbors. For the triangular lattice, and for 3 vectors with angles $2\pi/3$, we obtain $\sum_1\geq\frac{1}{3}\sum_2$, which is in \cite{bs2} too. Since our crystal is formed by triangular lattices, in 4 different ways, this gives another proof of the inequality (1) in Theorem 3.2, for the spins $S$. For the square lattice $\mathbb Z^2$ and for the vectors $\pm e_1,\pm e_2$ we obtain
$$\sum_1E_{ij}\geq\frac{1}{4}\sum_2E_{ij}+\frac{1}{8}\sum_3E_{ij}$$
with the third neighbors being at distance 2. In our case, we obtain:

\begin{theorem}
For spins $S$ with $J_1>0$, $0\leq r\leq1/4$ and $t\geq0$, the ferromagnetic state has maximal energy, for all the pieces $F_L$, if and only if $r+6t\leq1$.
\end{theorem}

\begin{proof}
With the 2 stars from section 3, Theorem 4.3 gives the inequalities (1) and (2) in Theorem 3.2, for the operators $E_{ij}$. Since $E_{ij}\geq0$, the convexity argument there gives the sufficiency. As for the necessity, this follows as before, by using the waves in the previous proof.
\end{proof}

Together with Theorem 3.2, this proves Theorem A for $r\leq1/4$. Let us discuss now the case $J_3=0$. The following result is from \cite{bs2}, where the crystal is cut into squares, and we present here a proof with octahedra, as the one for classical spins, where the only new thing is the formula for the square of the sum of 2 spins:

\begin{theorem}
For spins $S$ with $J_1>0$ and $J_3=0$, the ferromagnetic state has maximal energy when
$$r\leq\frac{2S}{2S+1}$$
and for one octahedron, with half of the couplings of first neighbors, this is optimal.
\end{theorem}

\begin{proof}
For an octahedron we add the opposite spins, and we obtain 3 spins $P_1,P_2,P_3$, having lengths $p_a\in\{0,1,\ldots,2S\}$. With $P_a^2=p_a(p_a+1)$, and with $l\leq p_1+p_2+p_3$ being the length of the total spin, the sum over the pairs of first neighbors is
$$\sum_{a<b}P_aP_b=\frac{1}{2}\left(l(l+1)-\sum_ap_a(p_a+1)\right)\leq\sum_{a<b}p_ap_b$$
The energy of an octahedron, with half of the couplings of first neighbors, is then
$$\frac{H_{octa}}{J_1}=\frac{1}{2}\sum_{a<b}P_aP_b-\frac{r}{2}\sum_ap_a(p_a+1)+3rS(S+1)$$
and by using $\sum_{a<b}p_ap_b\leq\sum_ap_a^2$ this is at most
$$\frac{1}{2}\sum_ap_a\left((1-r)p_a-r\right)+3rS(S+1)$$
For $r\leq1$ the function $p((1-r)p-r)$ is convex, so its maximum over $[0,2S]$ is at $p=0$ or at $p=2S$. The value at $0$ is $0$, and the value at $2S$ is positive when $2S(1-r)\geq r$, which means $r\leq2S/(2S+1)$. Under this assumption the maximum is at $p_1=p_2=p_3=2S$, where we have equality everywhere, for the ferromagnetic state. Since $H$ is the sum of the energies of the octahedra, this gives the result. Finally, for a bigger $r$, the states of the octahedron with $p_1=p_2=p_3=0$ have more energy.
\end{proof}

By convexity, for the spins $S$ and $r,t\geq0$ the ferromagnetic state has maximal energy below the polygonal line joining $(0,1/6)$, $(1/4,1/8)$ and $(2S/(2S+1),0)$. For $S=1/2$ we obtain $r\leq1/2$, which is the same bound as the one coming from Theorem 3.2 (3), in all the representations. We will see in the next 2 sections that a bigger region can be obtained with a computer, which for the small spins is much better. When $S\to\infty$ we obtain the classical threshold, which is 1, and the error is of order $1/S$. As explained in \cite{bs2}, this order is the correct one, because we can put antiferromagnetic states on the 4 cubic crystals formed by the second neighbors. Here is a version of this argument with an explicit state, and with a constant which is proved:

\begin{theorem}
For spins $S$ with $J_1>0$ and $J_3=0$, the ferromagnetic state does not have maximal energy when $r>1/(1+6/(155S))$.
\end{theorem}

\begin{proof}
Let us take $4|L$, so that the cubic crystals have even sides, which are at least 4. On one of them, with $n$ points, we consider the energy $\sum S_iS_j$ over the $3n$ pairs of neighbors. We start with the state having alternating values $S_i^z=\pm S$, and for a set $U$ with $2m$ points, let $e_U$ be the state obtained by replacing $\pm S$ by $\pm(S-1)$ at the points of $U$. Let $d(U)$ be the number of ways of cutting $U$ into pairs of neighbors, with $d(\emptyset)=1$. With $x>0$, we use the following state, which is a superposition of all the sets of disjoint pairs:
$$\Phi=\sum_U(-x)^md(U)e_U$$
We have $||\Phi||^2=\sum_Ux^{2m}d(U)^2$, which is the sum over the pairs $(M,M')$ of such sets of disjoint pairs, covering the same set $U$, with weights $x^{2m}$. We denote by $\mathbb E$ the average with respect to these weights, by $I$ the number of pairs of neighbors in $U$, and we set $k=\mathbb E(m)/n$ and $h=\mathbb E(I-m)/n$, which are positive.

The average of $\sum S_i^zS_j^z$ on $e_U$ is $-3nS^2+12Sm-I$. The other terms insert or delete a pair, with coefficient $S$, and since $\sum_{e\subset U}d(U-e)=m\,d(U)$, by marking one of the pairs, they contribute $-2Sm/x$ in average. Thus the energy per point is
$$e=-3S^2-\left(\frac{2S}{x}-12S+1\right)k-h$$
In order to estimate $k$, we look at the pairs which are both in $M$ and $M'$. By deleting them, or inserting them, their average number is $x^2$ times the average number of pairs of neighbors outside $U$, which is $3n-12m+I$. Since there are at most $m$ such pairs, we obtain
$$k\geq x^2(3-11k+h)\quad,\quad k\geq\frac{3x^2}{1+11x^2}$$
With $x=1/12$ we have $k\geq3/155$, and so $e\leq-3S^2-(12S+1)k\leq-3S^2-36S/155$.

We put now such a state on each of the 4 cubic crystals, with a rotation for each of them. If these rotations are random and independent, then the average of each product $S_iS_j$ of first neighbors is 0, and so for some choice of them, the energy of the first neighbors is at least 0. The total energy per point is then at least $rJ_1(3S^2+36S/155)$, and for the ferromagnetic state it is $(6-3r)J_1S^2$. Thus we have a better state when $r(6S^2+36S/155)>6S^2$, as claimed.
\end{proof}

With $6/155\geq0.0387$ we obtain Theorem B, by combining the above 2 results. The states $\Phi$ are related to those used in the coupled cluster method, see \cite{fbi}, and the above formulae are verified with {\tt matchings.py}, on small cubes. For big spins, the approximate theory of spin waves, with the 4 cubic crystals being independent, gives the constant $0.05$ in \cite{bs2}, instead of $0.0387$. We do not know what happens between the 2 bounds, and whether there is only one transition, from the ferromagnetic state to the states with opposite second neighbors. For $S=7/2$, as for the above europium compounds, the 2 bounds are $0.875$ and $0.989$, and so there is not much room left. We will come back to these questions for the spins $1/2$.

\section{Spins one half and 19 points}

For spins $1/2$ we can use bigger pieces than the octahedra. Let $C$ be a finite set of points, symmetric under the 48 symmetries of the cube, and choose a number $w_{ij}\in\mathbb R$ for each pair of points in $C$, in a symmetric way. If the operator
$$\sum_{i<j}w_{ij}T_{ij}$$
on $C$ is positive, then by summing over all the translations of $C$ we obtain a positive operator on the crystal. We can arrange for the sums of the weights to be $6$ for the first neighbors, $-3r$ for the second neighbors, and 0 for the other distances, and then we obtain $\sum_1T_{ij}\geq r\sum_2T_{ij}$. The pairs at other distances disappear when we sum, but they are useful, because they improve the number $r$. With $C$ being an octahedron we obtain $1/2$. Finding the best weights is a convex problem, which can be solved by linear programming, by adding at each step the vectors on which the operator is negative. With the programs {\tt sets.py} and {\tt corner.py} we obtain the following numbers:

\begin{center}
\begin{tabular}{|c|c|c|}
\hline
piece $C$&points&best $r$\\
\hline
octahedron&6&0.5000\\
\hline
cube, with the centers of the faces&14&0.5911\\
\hline
a point and its first neighbors&13&0.6385\\
\hline
a tetrahedron, and the next 12 points&16&0.6890\\
\hline
a point, its first and second neighbors&19&0.7498\\
\hline
\end{tabular}
\end{center}

With the 19 points, but with weights only for the first and second neighbors, we would obtain 0.7357. This computation uses matrices of size 92378. In order to have a proof, we have to fix the weights, and to show that one precise matrix is positive. We have here the following result:

\begin{theorem}
For spins $1/2$ we have $\sum_1T_{ij}\geq0.749\sum_2T_{ij}$. As a consequence, for all the spins $S$ with $J_1>0$ and $J_3=0$ the ferromagnetic state has maximal energy when $r\leq0.749$.
\end{theorem}

\begin{proof}
The second assertion follows from the first one, by Theorem 4.1. For the first one we use the 19 points, with the following weights, multiplied by $10^6$, and with the notations $0,1,2$ for the center, its first neighbors, and its second neighbors. The weights for this theorem are in the column $r=0.749$, and the other 2 columns will be used in section 6:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
pairs&distance&number&$r=0.55$&$r=0.749$&$r=1$\\
&&&$t=0.063$&$t=0$&$t=-0.131$\\
\hline
01&$\sqrt2$&12&402622&420452&463768\\
\hline
11&$\sqrt2$&24&$-14498$&$-56223$&$-45576$\\
\hline
12&$\sqrt2$&24&63187&95997&63692\\
\hline
02&2&6&$-145462$&$-276800$&$-376818$\\
\hline
11&2&12&$-64769$&$-48850$&$-61591$\\
\hline
11&$\sqrt6$&24&$-42884$&$-35152$&$-40014$\\
\hline
12&$\sqrt6$&24&11384&35152&105514\\
\hline
11&$\sqrt8$&6&$-7856$&$-3516$&$-49862$\\
\hline
22&$\sqrt8$&12&3928&1758&24931\\
\hline
\end{tabular}
\end{center}

The other pairs have weight 0. In each column the sums over the pairs at distance $\sqrt2,2,\sqrt6,\sqrt8$ are exactly $6,-3r,-12t,0$, times $10^6$. It remains to prove that the operator is positive. Since it commutes with the rotations of the spins, and all the representations of $SU_2$ appearing here contain a vector with $S^z=1/2$, it is enough to look at the configurations with 10 spins up and 9 down. We use also the 3 reflections of the coordinates, and we obtain 8 blocks, which up to permutations of the coordinates are 4, having sizes 12535, 11789, 11239, 10759. In the basis formed by the signed sums over the orbits, and with the above integer weights, we have then 4 matrices $K$ with integer entries, and we have to prove that they are positive.

In the first block the vector with all the entries 1, coming from the ferromagnetic state, is in the kernel, and so we can remove one row and one column, because any vector can be made 0 at one place by adding a multiple of this one. For each matrix we compute then, in floating point, a triangular matrix $A$ with $AA^t\simeq K-32$, and we multiply again, in order to compare. With the usual bounds for the rounding errors, see \cite{rum}, we obtain that the norm of $AA^t-(K-32)$ is less than 3, and so $K\geq29$, and we are done. The program {\tt certify.py} does this, in some 20 minutes, for the 3 columns.
\end{proof}

In the other direction, the energy of the antiferromagnet on the cubic crystal is well-known numerically. For spins $1/2$ it is about $-0.902$ per point \cite{ohz}, and the argument of \cite{bs2} with the 4 independent crystals, as in the proof of Theorem 4.6, gives the bound $r\leq1.5/(0.75+0.902)=0.908$. With the state in Theorem 4.6 we obtain almost the same thing, with a proof:

\begin{theorem}
For spins $1/2$ and $J_3=0$, the ferromagnetic state does not have maximal energy when $r\geq0.912$.
\end{theorem}

\begin{proof}
With the notations from the proof of Theorem 4.6, we improve the estimates there, by looking at small configurations. A given point is in $U$ with probability $2k$, and so 4 given points are all outside $U$ with probability at least $1-8k$. We have:

(1) There are $3n$ squares in the crystal. If the 4 points are outside $U$ we can insert the 2 pairs in one direction in $M$, and the 2 pairs in the other direction in $M'$, with weight $x^4$, and there are 2 ways of doing this. Thus the average number of such squares is at least $6nx^4(1-8k)$, and each of them gives 2 pairs which are in $M$ and not in $M'$, and 2 pairs which are in $M'$ and not in $M$.

(2) There are $3n\cdot5^2$ paths with 3 steps. If the 4 points are outside $U$ we can insert the first and the last pair, both in $M$ and $M'$, with weight $x^4$. The pair in the middle is then in $U$, but not in $M$ or $M'$, and it determines the path, along with its 2 partners. Thus there are in average at least $75nx^4(1-8k)$ such pairs.

By using (1) for $k$, and both (1) and (2) for $h$, we obtain the following estimates:
$$k\geq x^2(3-11k+h)+12x^4(1-8k)\quad,\quad h\geq87x^4(1-8k)$$
With $x=1/10$ this gives $k\geq10429/373432$, and then, since $5k+87x^4(1-8k)$ increases with $k$, the energy per point is $e=-3/4-5k-h\leq-3/4-g$, with $g=13667/93358=0.1463\ldots$ Thus, as before, we have a better state when $r(3/4+g)>(6-3r)/4$, which means $r>140037/153704=0.9110\ldots$
\end{proof}

The energy that we obtain is $-0.8963$, to be compared with the numerical value $-0.902$, so there is not much to gain with independent cubic crystals. We have tried small pieces where the 4 cubic crystals are entangled too, and there the improvement was very small.

We can now study the limit $T\to-0$, in the infinite crystal. With $N$ being the number of points, let us write, for $b>0$, and with $b=-\beta=1/k|T|$:
$$\varphi(b)=\lim_{N\to\infty}\frac{1}{N}\log Tr(e^{bH})$$
This limit exists, and it is the same for other boundary conditions. We denote by $E_f$ the energy per point of the ferromagnetic state. We have then:

\begin{theorem}
For spins $S$ with $J_1>0$, $J_3=0$ and $r<0.749$ there are constants $C>c>0$ such that
$$bE_f+cb^{-3/2}\leq\varphi(b)\leq bE_f+Cb^{-3/2}$$
for $b$ big enough, and the entropy per point is between $cb^{-3/2}$ and $Cb^{-3/2}$.
\end{theorem}

\begin{proof}
We have $NE_f-H=J_1(\sum_1E_{ij}-r\sum_2E_{ij})$. The vectors $(1,1,0),(1,0,1),(0,1,1)$ form a basis of $F$, and so the pairs in these directions form a cubic crystal $\mathbb Z^3$. Let $K$ be the sum of the operators $E_{ij}$ over these pairs. We claim that there are constants $C'>c'>0$ such that
$$c'K\leq NE_f-H\leq C'K$$
At left, Theorem 5.1 shows that we can take $c'=J_1$ when $r\leq0$, and $c'=J_1(1-r/0.749)$ when $r>0$, because $\sum_1E_{ij}\geq K$. At right, we can join the points of any pair by a path in $\mathbb Z^3$, and use several times the inequality $E_{ij}\leq2(E_{il}+E_{lj})$, which is Theorem 4.2 with $n=2$.

Now if $A\leq B$ then $Tr(e^A)\leq Tr(e^B)$, and so $\psi(b)=\varphi(b)-bE_f$ is between the same quantities for the energies $-C'K$ and $-c'K$, which are usual ferromagnets on $\mathbb Z^3$, up to the boundary, which does not matter in the limit. By the theorem of Correggi, Giuliani and Seiringer \cite{cgs}, these quantities are equivalent for $b\to\infty$ to constants times $b^{-3/2}$, which gives the first assertion.

Regarding the entropy, $\psi$ is convex, positive and decreasing, and the entropy is $\psi(b)-b\psi'(b)$, at the points where the derivative exists, which is bigger than $\psi(b)$. By convexity we have
$$-\psi'(b)\leq\frac{\psi(b/2)-\psi(b)}{b/2}\leq2C(b/2)^{-3/2}b^{-1}$$
and so the entropy is at most a constant times $b^{-3/2}$, as claimed.
\end{proof}

This finishes the proof of Theorem C, because the free energy per point is $kT$ times $-\varphi$. Also, the above inequality with $c'>0$ shows that the states of maximal energy are only the ferromagnetic ones, which are symmetric in the $2SN$ spins $1/2$, and form a space of dimension $2SN+1$.

Let us mention that the existence of an order at $T<0$, in the sense of a spontaneous magnetization, is not proved here. For the usual ferromagnet, and for positive couplings of finite range, this was recently announced in \cite{oa1}, \cite{oa2}, but these results do not cover couplings of both signs, as those of rhodium.

There is a similar phenomenon on the square lattice, where the classical threshold is $1/2$, and where the computations in \cite{rds} suggest about 0.39 for spins $1/2$. In our case, the computations with the above pieces suggest that the threshold is somewhere between 0.75 and 0.91, close to the above proved bounds.

\section{Third neighbors and dipolar forces}

We know from sections 3 and 4 that in the presence of third neighbors, with $0\leq r\leq1/4$, the region where the ferromagnetic state is optimal is the same for classical and for quantum spins. For spins $1/2$ we can go further with the 19 points, by asking for the sum of the weights of the third neighbors to be $-12t$. Here are the biggest $t$ found by the program {\tt corner.py}, for $r\leq0.749$, compared with the classical bound:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$r$&0.25&0.36&0.45&0.55&0.60&0.70\\
\hline
$t$, with 19 points&0.1250&0.1067&0.0874&0.0641&0.0502&0.0181\\
\hline
$(1-r)/6$&0.1250&0.1067&0.0917&0.0750&0.0667&0.0500\\
\hline
\end{tabular}
\end{center}

Thus the 2 regions coincide up to $r=0.36$, numerically. This can be proved, by using weights for which the linear functions have energy 0 too, and here is the result, which finishes the proof of Theorem A:

\begin{theorem}
For spins $1/2$, and then for all the spins $S$, with $J_1>0$, $0\leq r\leq0.36$ and $t\geq0$, the ferromagnetic state has maximal energy, for all the pieces $F_L$, if and only if $r+6t\leq1$.
\end{theorem}

\begin{proof}
The condition is necessary because of the waves in the proof of Theorem 4.3. Conversely, by Theorem 3.2, Theorem 4.1 and convexity, it is enough to look at spins $1/2$, at the point $r=0.36$, $t=0.64/6$. We use the 19 points with the following weights, multiplied by $3\cdot10^5$, with the notations from the proof of Theorem 5.1:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
pairs&01&11&12&02&11&11&12&11&22\\
\hline
distance&$\sqrt2$&$\sqrt2$&$\sqrt2$&2&2&$\sqrt6$&$\sqrt6$&$\sqrt8$&$\sqrt8$\\
\hline
weight&114816&6491&11101&$-14718$&$-19641$&$-15000$&$-1000$&1742&$-871$\\
\hline
\end{tabular}
\end{center}

\noindent The sums over the 4 distances are $6,-3r,-12t,0$. At each of the 19 points $x_i$ we have $\sum_jw_{ij}(x_i-x_j)=0$, which means that for a single random walk the linear functions are in the kernel. For 10 spins up and 9 down we obtain 3 vectors in the kernel, which are the functions $\sum_ix_i$, with the sum over the spins which are down. They are in the blocks of size 11789, one in each of them, and we can remove one row and one column of these blocks, as we did for the first block. With this change, the proof is the same as for Theorem 5.1, with the program {\tt certify.py}.
\end{proof}

With the 19 points we cannot go much further, because at $r=0.365$ the program {\tt exact.py} finds no good weights. When $t<0$ the third neighbors help the ferromagnetic state, and for $r=1$ we obtain $t=-0.1304$. By putting everything together, we have:

\begin{theorem}
For all the spins $S$, with $J_1>0$, the ferromagnetic state has maximal energy when $(r,t)$ is in the region formed by the points which are smaller, for both coordinates, than a point of the polygonal line joining
$$\left(0,\frac{1}{6}\right)\ ,\ \left(0.36,\frac{0.64}{6}\right)\ ,\ (0.55,0.063)\ ,\ (0.749,0)\ ,\ (1,-0.131)$$
and in the interior of this region, the conclusions of Theorem 5.3 hold.
\end{theorem}

\begin{proof}
For spins $1/2$ the first 2 points come from Theorem 6.1, and the other 3 points from the 3 columns in the proof of Theorem 5.1, where the program {\tt certify.py} shows that the matrices are positive. The set of good points is convex, and when we make $r$ or $t$ smaller we add positive operators, which gives the first assertion for spins $1/2$, and then for all the spins, by Theorem 4.1. Finally, if $(r,t)$ is in the interior, then so is $(r,t)/(1-c)$ for $c>0$ small, which gives $\sum_1E_{ij}-r\sum_2E_{ij}-t\sum_3E_{ij}\geq c\sum_1E_{ij}$, and the proof of Theorem 5.3 applies.
\end{proof}

In the other direction, we have 2 obstructions, coming from a single wave, and from the antiferromagnetic states in section 5, and the result is as follows:

\begin{theorem}
For spins $1/2$ and $J_1>0$, if the ferromagnetic state has maximal energy for all the pieces $F_L$, then we have
$$r+6t\leq1\quad,\quad3.29r+6t\leq3$$
and these $2$ lines meet at $r=0.873\ldots$ and $t=0.021\ldots$
\end{theorem}

\begin{proof}
The first condition comes from the waves with small frequency, as in the proof of Theorem 2.3, and this works for any signs of $r,t$. For the second one, when $r\geq0$ we use the state in the proof of Theorem 5.2. The third neighbors of a point are all in the other 3 cubic crystals, as the first neighbors, and so with random rotations the average of these terms is 0, and the energy per point can be made at least $r(3/4+g)J_1$. Since for the ferromagnetic state we have $(1.5-0.75r-3t)J_1$, we obtain $(3+2g)r+6t\leq3$, and $2g\geq0.29$. As for the case $r<0$, here the first condition is stronger.
\end{proof}

With the numerical value $-0.902$ from \cite{ohz}, the second condition becomes $3.304r+6t\leq3$, and the 2 lines meet at $r=0.868$. It is not clear whether there is something else between these 2 obstructions. On the line $r+6t=1$ we have computed the energies of 2 waves with total momentum 0, with {\tt waves.py}, on the pieces with $8\leq L\leq24$, and for $r\leq0.8$ they are never better than the ferromagnetic state. Thus the region given by the 2 lines could be quite close to the truth, and we will come back to this in section 9.

Here is a picture of this region. The dashed line is $r+6t=1$, which is the classical bound for $r,t\geq0$, the dotted line is the second condition in Theorem 6.3, the magenta line is the one in Theorem 6.2, and the blue curve represents the couplings of rhodium with $|J_3|\leq2$ Hz:

\begin{center}
\begin{tikzpicture}[xscale=9,yscale=13]
\fill[magenta!10](-.12,-.2)--(-.12,.16667)--(0,.16667)--(.36,.10667)--(.55,.063)--(.749,0)--(1,-.131)--(1,-.2)--cycle;
\draw[->](-.12,0)--(1.15,0)node[right]{$r$};
\draw[->](0,-.2)--(0,.21)node[above]{$t$};
\draw[dashed](0,.16667)--(1,0);
\draw[dotted,very thick](.8734,.0211)--(1.15,-.1306);
\draw[magenta,very thick](-.12,.16667)--(0,.16667)--(.36,.10667)--(.55,.063)--(.749,0)--(1,-.131)--(1,-.2);
\draw[blue,very thick](.106,.128)--(.228,.096)--(.340,.065)--(.444,.033)--(.545,0)--(.644,-.034)--(.744,-.071)--(.846,-.110)--(.951,-.153);
\foreach\x/\y in{0/.16667,.36/.10667,.55/.063,.749/0,1/-.131}\fill[magenta](\x,\y)ellipse(.007 and .005);
\fill[blue](.545,0)ellipse(.007 and .005);
\node[below left]at(0,0){0};
\node[above]at(1,.004){1};\draw(1,-.005)--(1,.005);
\node[below left]at(.765,-.003){0.749};
\node[below left]at(.56,-.003){0.545};
\node[left]at(0,.18){$1/6$};
\node[blue]at(.45,-.11){rhodium};
\end{tikzpicture}
\end{center}

Let us explain now where this curve comes from. In \cite{jlk} the sum of the couplings of a spin is determined from the resonance experiments in \cite{tkl}, and the sum of their squares from the local field, which measures the entropy at high temperatures. With $J_3=0$ there are 2 solutions, and the one having $|J_1|>|J_2|$ is
$$J_1=14.9\quad,\quad J_2=-8.12$$
in Hz. With third neighbors we have a curve, given by the equations in Theorem D, where we have rounded the 2 numbers. The authors consider $|J_3|\leq2$ as the most plausible, since $J_1$ and $J_2$ have different signs in copper and silver too, and the couplings should decrease with the distance. We can now prove Theorem D:

\begin{theorem}
For all the couplings on the above curve, with $|J_3|\leq2$ Hz and $J_1>13$ Hz, the point $(r,t)$ is in the interior of the region in Theorem 6.2.
\end{theorem}

\begin{proof}
With $z=J_3$ and $y=130-24z$ the equations give, on our branch,
$$J_1=\frac{1}{18}\left(y+\sqrt{9(3060-24z^2)-y^2/2}\right)\quad,\quad J_2=\frac{y}{6}-2J_1$$
Here are some of the values, along with the biggest $t$ allowed by the polygonal line:

\begin{center}
\begin{tabular}{|c|c|c|c|c|c|}
\hline
$J_3$&$-2$&$-1$&0&1&2\\
\hline
$J_1$&15.67&15.46&14.90&14.07&13.04\\
\hline
$J_2$&$-1.68$&$-5.26$&$-8.13$&$-10.48$&$-12.41$\\
\hline
$r$&0.107&0.340&0.546&0.745&0.952\\
\hline
$t$&0.128&0.065&0&$-0.071$&$-0.153$\\
\hline
allowed $t$&0.149&0.110&0.064&0.001&$-0.106$\\
\hline
\end{tabular}
\end{center}

In order to have a proof for the whole curve, observe that $J_1$ is a concave function of $z$. By looking at $z=\pm2$ we obtain $J_1>13$ and $0<r<1$, and by solving equations of degree 2 we obtain $J_1<15.7$ and $J_1<15-3z/4$. Now if $t=a-dr$ is one of the 4 lines of the polygon, we have
$$J_1(a-dr-t)=(a-2d)J_1+\frac{dy}{6}+z$$
and since $a<2d$, we can replace $J_1$ by one of its 2 upper bounds, and we obtain a function which is linear in $z$. We use the first bound for the first 2 lines, and the second bound for the other ones, and the minimal values at $z=\pm2$ are then bigger than $0.3$, for all the 4 lines. These computations are done with {\tt couplings.py}, in exact arithmetic.
\end{proof}

The numbers used here are the central ones. The experimental errors in \cite{jlk} are of about $8\%$ for the sum of the couplings, and $6\%$ for the local field, and they leave some room for other couplings. For instance $J_1=16.5$, $J_2=-4.6$, $J_3=-2$ cannot be excluded in this way, and here $r+6t$ is slightly bigger than 1, so that the ferromagnetic state is no longer optimal.

Finally, let us discuss the dipolar forces, which in rhodium are not small. They are given by
$$H_d=\sum_{i<j}D_{ij}\left(S_iS_j-3(S_iu_{ij})(S_ju_{ij})\right)$$
with $u_{ij}$ being the unit vector in the direction $ij$, and with $D_{ij}$ being proportional to $|i-j|^{-3}$, equal to 8.63 Hz for the first neighbors, when including the small anisotropic part of the exchange \cite{jlk}. The ferromagnetic state is no longer an eigenvector, and we have no theorem. For classical spins, we can compute as in \cite{olo} the extreme eigenvalues of the matrices $J(q)+D(q)$ of size 3, which decide the order in the mean field theory. With the program {\tt dipole.py}, which uses the Ewald sums, and with $J_3=0$, we obtain the following values, in Hz:

\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
waves&exchange only&with dipolar forces&direction of the spins\\
\hline
$q\to0$&130.1&232.3&parallel to $q$\\
\hline
$q\to0$&130.1&79.0&orthogonal to $q$\\
\hline
$q=(\pi/2,\pi/2,\pi/2)$&48.7&137.0&parallel to $q$\\
\hline
$q=(\pi,0,0)$&$-108.3$&$-134.8$&orthogonal to $q$\\
\hline
\end{tabular}
\end{center}

The biggest eigenvalue, on a grid, is the first one, and the smallest one is the last one. Thus the mean field theory predicts for $T>0$ the order of type I, with the spins in the planes orthogonal to $q$, below 1.6 nK, and for $T<0$ a ferromagnetic order, above $-2.8$ nK, with the magnetization changing slowly along its own direction, which suggests domains, as those observed in silver \cite{hnv}. Thus the dipolar forces seem to help the ferromagnetic order at $T<0$, but this is only an indication, and the precise form of the order is a different question.

\section{The susceptibility series}

We turn now to the spins at high temperatures, of both signs. We first look at the exchange only, with $J_3=0$, and we normalize the susceptibility as follows:
$$X=\frac{4}{N}\sum_{i,j}<S_i^zS_j^z>$$
Thus $X=1$ for free spins, and $1/\chi$ is proportional to $T/X$. Such series have a long history. With first neighbors only, and for our crystal, a series can be found in \cite{bge}, the series with first and second neighbors go back to \cite{dwo}, \cite{wjo}, \cite{wda}, and general methods, which go up to order 10, for any couplings and any spins, are explained in \cite{lsr}. Here we need the coefficients as polynomials in $J_2/J_1$, with the 2 couplings having opposite signs.

By expanding $e^{-\beta H}$ we obtain a series in $\beta$, with coefficients given by the numbers of the various graphs in the crystal. We have computed this series by using the connected sets with at most 7 points, for the relation of being first or second neighbors. Their numbers, up to translations, are
$$1\ ,\ 9\ ,\ 113\ ,\ 1647\ ,\ 26121\ ,\ 437400\ ,\ 7607285$$
and they form 7316 different graphs. For each of them, the traces of the powers of $H$ are computed in exact arithmetic, and the contributions of the smaller sets are removed. The programs are {\tt animals.cpp} and {\tt series.py}, and the result is as follows:

\begin{theorem}
For spins $1/2$ with $J_3=0$, in the infinite crystal, or on $F_L$ with $L>14$, and with $y=-\beta J_1/4$ and $u=J_2/J_1$, we have
$$X=\sum_{n=0}^6\frac{a_n(u)}{n!}\,y^n+O(y^7)$$
with the polynomials $a_n$ being as follows:
\begin{align*}
a_0=&\ 1\\
a_1=&\ 12+6u\\
a_2=&\ 240+288u+48u^2\\
a_3=&\ 6624+13104u+6048u^2+528u^3\\
a_4=&\ 234720+646272u+536256u^2+133632u^3+7920u^4\\
a_5=&\ 10208832+35834880u+43632000u^2+20423040u^3\\
&+3300480u^4+149856u^5\\
a_6=&\ 526810176+2245676544u+3592052352u^2+2569950720u^3\\
&+782868096u^4+92289024u^5+3169248u^6
\end{align*}
The same method gives the series for $\log Z$ up to order $7$.
\end{theorem}

\begin{proof}
A connected graph having $n$ edges has at most $n+1$ points, and a term of order $n$ in the expansion of $X$ involves at most $n$ different pairs, which must be connected. Thus the sets with at most 7 points give all the terms up to order 6. The same argument works for $\log Z$ at order 7, where the only graphs with 8 points are the trees, with each edge used once, and their contribution is 0, because at a point having a single edge we have the trace of a single spin operator.
\end{proof}

With $u=0$ we obtain the known series from \cite{bge}, and the coefficients of $u^n$ in $a_n$, which are $1,6,48,528,7920,149856,3169248$, are those for the cubic crystal, as they should.

The first terms can be understood by hand, for any couplings, and including the dipolar forces, as in \cite{jlk}. The result is as follows, with $\chi$ being the susceptibility in one of the directions of the cube, defined as the second derivative of $\log Z$ with respect to the magnetic field, and $C$ being the constant in the Curie law $\chi\simeq C/T$:

\begin{theorem}
For spins $1/2$ in a cubic crystal where all the points are equivalent, in a sample having the shape of an ellipsoid along the axes, with couplings $J_{ij}$ having the symmetries of the cube, and with dipolar forces $D_{ij}$, we have as a series in $1/T$, for both signs of $T$,
$$\frac{C}{\chi}=T-\theta+\frac{b}{T}+O(T^{-2})$$
where $\theta$ is the usual Curie-Weiss temperature, and where
$$b=\frac{1}{16k^2}\sum_j\left(2J_{0j}^2+3D_{0j}^2\right)$$
is positive, with the sum being over the points $j\neq0$.
\end{theorem}

\begin{proof}
Let $K_{ij}$ be the matrix of size 3 of the coupling between $i,j$, so that $K_{ij}=J_{ij}+D_{ij}(1-3u_{ij}u_{ij}^t)$. At order 2 the expansion of $\chi T/C$ has 2 types of terms. The paths $0-i-j$ with $j\neq0$ contribute $(K_{0i}K_{ij})_{zz}/16k^2$, and the sum of these numbers, if we add the paths with $j=0$, is $\theta^2$. The terms with a single pair $0,j$ contribute $-J^2/16-D^2/16$, divided by $k^2$, after averaging over the symmetries of the cube. Indeed, for 2 spins with coupling $diag(a_1,a_2,a_3)$ the response in the third direction is $1-\beta a_3/4-\beta^2(a_1^2+a_1a_2+a_2^2)/48+\ldots$, and we can use this with $J+D,J+D,J-2D$. The paths with $j=0$, which we have to remove, contribute $(K_{0i}^2)_{zz}/16$, which in average is $(J^2+2D^2)/16$. Thus
$$\frac{\chi T}{C}=1+\frac{\theta}{T}+\frac{\theta^2-b}{T^2}+\ldots$$
with $b$ being as in the statement, and by taking the inverse we obtain the result. The terms with 2 spins can be verified with the program {\tt pair.py}.
\end{proof}

Since $b/T$ has the sign of $T$, the term $b/|T|$ increases $1/|\chi|$ for both signs of the temperature, exactly as an antiferromagnetic coupling does. Now assume that $\theta<0$, as in rhodium. Then for $T<0$ we have
$$\frac{C}{|\chi|}\simeq|T|-|\theta|+\frac{b}{|T|}$$
and so the spins look ferromagnetic when $|T|$ is big, and then they look antiferromagnetic, in the sense that $|\chi|$ is smaller than for free spins, when $|T|<b/|\theta|$. In practice, near this temperature the other terms are important too. For rhodium with exchange only we have $\theta=-1.56$ nK and $b=0.88$ nK$^2$. The dipolar forces contribute 0.46 nK$^2$ to $b$, and they change $\theta$ in a way which depends on the shape of the sample, and for the sample in \cite{jlk} we obtain $\theta=-1.09$ nK. Thus the above change of behavior is at about 1.2 nK, but at such temperatures the series is not reliable with these terms only, and this is just an order of magnitude.

Here is the picture for rhodium with exchange only, $J_3=0$, obtained from the approximants of type $[3/3]$ of the series of $1/X$. The curves are $|T|/X$ as a function of $|T|$, in nK, in blue for $T>0$ and in magenta for $T<0$, the dashed lines are those of the Curie-Weiss law, and the dotted one is for free spins:

\begin{center}
\begin{tikzpicture}[scale=.85]
\draw[->](0,0)--(7.6,0)node[right]{$|T|$};
\draw[->](0,0)--(0,7.6)node[above]{$|T|/X$};
\foreach\x in{1,...,7}{\draw(\x,.07)--(\x,-.07)node[below]{\x};\draw(.07,\x)--(-.07,\x)node[left]{\x};}
\draw[dotted,thick](0,0)--(7.3,7.3);
\draw[dashed,blue](0,1.56)--(5.7,7.26);
\draw[dashed,magenta](1.56,0)--(7.3,5.74);
\draw[blue,very thick]plot[smooth]coordinates{(1.25,3.45)(1.5,3.61)(2,3.98)(2.5,4.40)(3,4.85)(4,5.78)(5,6.74)(5.5,7.22)};
\draw[magenta,very thick]plot[smooth]coordinates{(.9,.02)(1,.08)(1.25,.24)(1.5,.43)(2,.83)(2.5,1.26)(3,1.71)(4,2.65)(5,3.61)(6,4.58)(7.2,5.76)};
\node[blue]at(1.9,5.6){$T>0$};\node[magenta]at(6,3.3){$T<0$};
\end{tikzpicture}
\end{center}

For $|T|$ not too small the approximants agree well. For $T<0$ they indicate that the susceptibility becomes infinite, at $-0.87$ nK for the type $[3/3]$, and at $-0.77$ and $-0.95$ nK for the types $[4/2]$ and $[2/4]$, while the mean field value is $-1.56$ nK. We used the program {\tt curie.py}. Other methods, in {\tt critical.py}, work well when $J_2=0$, but not for rhodium, where the series is too short, because of the cancellations between $J_1$ and $J_2$. Thus this number is only an indication.

\section{Energy and entropy bounds}

At low temperatures the above series are not useful, and we look now for bounds. We use the following general fact, which is an analogue of the methods in section 5, for positive entropy:

\begin{proposition}
Let $C$ be a set of $n$ points, and $h$ be an energy on $C$, such that the sum of its translations on $F_L$ is $H$. If a state of $F_L$ which is invariant under translations has energy $E$ and entropy $s$ per point, then there is a state of $C$ with energy $E$ and entropy at least $ns$.
\end{proposition}

\begin{proof}
We take the restriction of the state to $C$, and we use a version of an argument of Shearer, see \cite{bsw}. Its energy, with respect to $h$, is $E$. Regarding the entropy, the strong subadditivity of Lieb and Ruskai \cite{lru} says that the entropies $S(A)$ of the restrictions satisfy $S(A\cup B)+S(A\cap B)\leq S(A)+S(B)$. Consider now the $N$ translations of $C$, which cover each point $n$ times. By replacing several times 2 sets $A,B$, none of them containing the other, with $A\cup B$ and $A\cap B$, which increases the sum of the squares of the cardinalities, we arrive to a family which is ordered by inclusion, which covers each point $n$ times, and so consists of $n$ copies of $F_L$, and of empty sets. Thus $nS(F_L)\leq NS(C)$, and since $S(F_L)=Ns$, this gives the result.
\end{proof}

When $s=0$ we obtain the usual bounds for the energy, as those of Anderson \cite{and}. In general, for a given entropy, the extreme energies on $C$ are those of the Gibbs states of $h$, or of states in the eigenspaces of the extreme eigenvalues, and so they can be computed. The assumption on the translations is not a problem, because by averaging over the translations the energy does not change, and the entropy can only increase. In the other direction, we can use product states, where each spin has polarization $p$, along the directions of a classical state. By Theorem 1.2, it is natural to write the entropy per point as $s=h(p)$, with $p$ being the polarization in a strong field. We obtain:

\begin{theorem}
For spins $1/2$ with $J_1=14.9$ Hz, $J_2=-8.12$ Hz, $J_3=0$, the minimal and maximal energies per point, $E_-$ and $E_+$, for an entropy $s=h(p)$ per point, satisfy the following bounds, in Hz:
\begin{center}
\begin{tabular}{|c|c|c|c|}
\hline
$p$&$s/\log2$&bounds for $-E_-$&bounds for $E_+$\\
\hline
0.30&0.934&$1.2$ and $8.8$&$1.4$ and $9.2$\\
\hline
0.60&0.722&$4.8$ and $15.4$&$5.8$ and $14.5$\\
\hline
0.83&0.420&$9.3$ and $18.0$&$11.2$ and $16.2$\\
\hline
0.95&0.169&$12.2$ and $18.1$&$14.6$ and $16.3$\\
\hline
1.00&0&$13.5$ and $18.1$&$16.26$ and $16.26$\\
\hline
\end{tabular}
\end{center}
\end{theorem}

\begin{proof}
For the product states, the energies are $p^2$ times those of the spins with $p=1$, which for spins $1/2$ are $-(J_1/2+3|J_2|/4)=-13.54$ for the order of type I, and $3J_1/2-3|J_2|/4=16.26$ for the ferromagnetic state. For the other bounds we use Proposition 8.1, with the 13 points formed by a point and its first neighbors, and with the weights which give the best bound at $s=0$. The program is {\tt window.py}.
\end{proof}

At $T<0$ the bounds become exact for $p=1$, in agreement with Theorem C. We can see that for $p=0.95$ the nuclei at $T<0$, in equilibrium, would have at least 90\% of the maximal energy, without knowing anything about their order, while at $T>0$ the situation is less clear, because we do not know the minimal energy of the quantum spins. The measurements of energy and entropy in \cite{ktl} could be compared with such bounds, after including the dipolar forces. For the polarization $0.60$, which was reached at $T<0$, the bounds for the energy are quite far from each other, and bigger pieces should be used. The 19 points from section 5 are a natural choice, but here we need all the eigenvalues of the matrices, and not only their positivity.

\section{Back to rhodium}

Let us go back to the experiments. For $T<0$, the results of section 6 say that, without dipolar forces, the states of maximal energy are ferromagnetic for the couplings coming from the central values of the experiments, and the dipolar forces seem to go in the same direction, for classical spins. Thus we expect rhodium to become ferromagnetic when $T\to-0$. In \cite{hvm} it was suggested, on the basis of the susceptibility, that both the minimal and the maximal energy correspond to antiferromagnetic orders. Such a situation would require other couplings, for instance with $r$ bigger than the threshold in Theorem C, and by Theorem D this does not happen for the newer values in \cite{jlk}, without dipolar forces.

Regarding the observed susceptibility, Theorem 7.2 shows that a deviation from the ferromagnetic Curie-Weiss law, in the antiferromagnetic direction, must exist. With the above numbers, the correction $b/|T|$ at 6 nK is 0.22 nK, to be compared with $|\theta|$, which is between 1.1 and 1.6 nK. Thus it is not negligible, but it does not explain a change of behavior at this temperature, and the spins should look really antiferromagnetic only at about 1 nK, which is close to the temperature where we expect the order. We do not know whether the difference comes from the couplings with more neighbors, or from the measurement of the temperature at $T<0$, which is a difficult matter.

The absence of order is not explained by our results. The polarization reached at $T<0$ was 0.60, and by Theorem 1.2 the order parameter can be at most 0.60. In silver the order at $T<0$ was observed for entropies below 82\% of the maximal one \cite{hnv}, and for rhodium a polarization of 0.60 gives 72\%. However, the coldest temperature reported for $T<0$ is $-750$ pK, which is comparable with our estimate for the transition with exchange only. For $T>0$, with entropies of 17\% of the maximal one, the absence of order is more surprising, and here the crystal is frustrated, with many classical states having the same energy.

Our results suggest several questions. The first one is about Theorem B and Theorem C:

\begin{question}
What is the exact value of the threshold $r_{1/2}$, and what are the states of maximal energy for $r$ between $r_{1/2}$ and $1$?
\end{question}

By Theorem C this threshold is between 0.749 and 0.912. With third neighbors, we have seen in section 6 that the region where the ferromagnetic state is optimal is contained in the one given by $r+6t\leq1$, and by the condition that the antiferromagnetic states with opposite second neighbors are not better. It is natural to ask whether these 2 regions are equal, for $r,t\geq0$, up to small corrections coming from the couplings between the 4 cubic crystals. With a computer, the pieces with 19 points can be replaced by bigger ones, and it would be interesting to see whether the bounds converge quickly. On the other hand, just before the transition, the ferromagnetic state can become unstable to groups of several waves, and there could be states which are neither ferromagnetic, nor antiferromagnetic.

The second question concerns the inequalities in all the representations. We have seen that in Theorem A a single random walk decides everything, when $r\leq1/4$, and that for the spins $S$ this holds up to $r=0.36$, but not up to $r=1$:

\begin{question}
For which weights $w_{ij}\in\mathbb R$, having both signs, and invariant under the translations, is $\sum w_{ij}T_{ij}$ positive in all the representations as soon as it is positive for a single random walk?
\end{question}

For positive weights the operator is always positive, and the question is about its gap, which is the Aldous conjecture. With both signs there are counterexamples, such as $r=1$ and $t=0$ above, and Theorem 4.3 gives many examples where the answer is positive, for any lattice, which can be combined. By Theorem 3.4, the obstructions come from entangled states, outside the hooks. In our crystal we do not know whether the number $1/4$ can be replaced by something bigger, in all the representations, and by Theorem 3.5 the octopus inequality is not enough for this. For the spins $S$, by Theorem 4.1 the question is only about the spins $1/2$.

Finally, the third question is about the experiments, and about the mathematics at low temperatures, of both signs:

\begin{question}
Is there an order in the crystal with $J_1>0$ and $J_2<0$, for spins $1/2$, when $T\to+0$ and when $T\to-0$, and at which entropies does it appear? What is the effect of the dipolar forces, for both signs of $T$?
\end{question}

For $T>0$ and $J_2\to-\infty$, each of the 4 cubic crystals becomes a big classical spin, and the order is that of Theorem 2.1, but for $r=0.545$ this is not clear. For $T<0$ we know the states of maximal energy, and by Theorem 5.3 the energy is comparable to that of a usual ferromagnet, so that perhaps the methods in \cite{oa1}, \cite{oa2} can be used. With the dipolar forces the ferromagnetic state is not an exact state, and it would be interesting to have inequalities which take them into account, perhaps by using the gap in Theorem 3.3.

\end{document}